\documentclass{amsart}
\usepackage[a4paper,top=0.91in,bottom=0.80in,left=0.88in,right=0.88in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Erdős Problem 69: A Short, Lean-Verified Proof by Exact Cancellation in a Determinant},pdfauthor={C. M. Hong}}
\newtheorem*{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\title[The prime Lambert sum]{Erd\H{o}s Problem 69: A Short, Lean-Verified Proof\\by Exact Cancellation in a Determinant}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{20 December 2026}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of Erd\H{o}s Problem 69 that is
significantly shorter than the original proof by Tao and Ter\"av\"ainen.
We prove that $\sum_p\varepsilon_p/(2^p-1)$ is irrational for every
choice of signs on the primes. The proof uses exact cancellation in a
determinant of binary tails to force divisibility by a large power of two.
Two applications of the Chinese remainder theorem align the tails and
prescribe a contribution to each diagonal entry. A first-moment estimate
controls the remaining terms, making the determinant nonzero and too small
for this divisibility.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\belowdisplayshortskip}{4pt}

\begin{theorem}\footnote{Erd\H{o}s \cite[p.~66]{E48} raised the question. See \cite[Theorem~1.3]{TT} for the positive case and \cite[Theorem~1(i)]{signed} for arbitrary signs.}
For any choice of signs $\varepsilon_p\in\{-1,1\}$ on the primes, put
$F(n)=\sum_{p\mid n}\varepsilon_p$. Then
\[
 S=\sum_{p\ \mathrm{prime}}\frac{\varepsilon_p}{2^p-1}
   =\sum_{n\ge1}\frac{F(n)}{2^n}\quad\text{is irrational}.
\]
\end{theorem}
The exact arithmetic of the weights matters. Hong~\cite[Theorem~4.3]{relations}
showed that arbitrarily small rational perturbations can make the all-positive
prime subseries rational while preserving the irrationality of every infinite
eventually periodic subseries.

\begin{proof}
The equality follows by absolute convergence and geometric expansion. Suppose $qS\in\Z$ for
some positive integer $q$. Multiplying by $2^{m-1}$ and removing the finite prefix gives integers
\[
 U(m)=q\sum_{j\ge0}\frac{F(m+j)}{2^{j+1}}\qquad(m\ge1).
\]
Iterating $2U(m-1)=qF(m-1)+U(m)$ gives, for $m>K$,
\begin{equation}\label{back}
 U(m)\equiv-q\sum_{h=1}^K 2^{h-1}F(m-h)\pmod{2^K}.
\end{equation}
For related carry recursions and estimates for binary tails of shifted divisor sums, see Hong~\cite{Hong,selected}.

\smallskip\noindent\textbf{Few values in each backward direction.}
Let $K$ tend to infinity. Take $N$ to be the product of the first
$t=\lceil4\log_2 K\rceil$ primes above $K$. By Bertrand's postulate \cite{B,E32}
$\log N=O((\log K)^2)=o(K)$. For $0\le x<N$, define $r_x$ in $[0,N)$
by inverting $x$ modulo each prime dividing $N$, sending zero to zero
in each coordinate. This permutes the rows. Yet for $1\le h\le K$,
\[
 \#\{r_x-hx:0\le x<N\}\le (h+1)N2^{-t}e^{3t/K}.
\]
Indeed, modulo each such prime $p$, the nonzero arguments $z$ and
$-1/(hz)$ give the same output. This involution has at most two fixed
points, giving at most $(p+3)/2$ outputs including zero. Multiply by
the Chinese remainder theorem (CRT), then allow $h+1$ integer lifts per
residue since the range has width less than $(h+1)N$.
Summing over $h$ gives $o(N)$ values even when counted separately by depth.

\smallskip\noindent\textbf{Divisibility of every determinant.}
Put $A=N!$, $d_x=1+Ax$. These labels are pairwise coprime, since a
common prime divisor would divide the difference of the indices and
hence $A$. All their prime factors exceed $N$. Use the CRT to choose a large $n$ satisfying
\[
 n\equiv-Ar_x\pmod{d_x^2}\quad(0\le x<N),\qquad
 m_x=(n+Ar_x)/d_x,
\]
and form the column $v(n)=(U(m_x))_x$. Since $d_x\mid m_x$, we have
$(d_x,m_x-h)=1$ for $1\le h\le K$. By additivity on coprime arguments,
\[
 F(m_x-h)=F\big(n-h+A(r_x-hx)\big)-F(d_x).
\]
By \eqref{back}, every column modulo $2^K$ is a combination of the fixed
vector $(F(d_x))_x$ and the indicator vectors of the level sets
of $x\mapsto r_x-hx$ for $1\le h\le K$. There are $s=o(N)$ vectors
in this list. For any matrix $V$ of $N$ such columns,
\begin{equation}\label{det}
 2^{K(N-s)}\mid\det V .
\end{equation}
Indeed, write each column as an integer combination of the list plus
$2^K$ times an integer vector. Expand by multilinearity.
Any term using more than $s$ columns from the list repeats a column,
so its permutation terms cancel in pairs. Each surviving term contains
at least $N-s$ factors of $2^K$.

\smallskip\noindent\textbf{A small nonzero determinant.}
Put $M=N^5$ and $D=\prod_x d_x$. By Bertrand's postulate there are at least $2M$ distinct primes
in $(Y,2^{2M}Y]$, where $Y=(AN)^2$. Choose $M$ of them with a
common sign $\sigma$.
Write $P$ for the product of these $M$ primes and $W=D^2P$. Then
$\log D=O(N^2\log N)$ and $\log W=O(M^2)$.

To form column $y$, impose also $n\equiv-Ar_y\pmod P$.
The CRT gives one class $n_0\bmod W$. Take $0\le n_0<W$ and
$n=n_0+uW$ with $u$ uniform on $1,\ldots,W$.
For $0\le j\le K$, a prime $p$ dividing $P$ divides $m_x+j$ precisely when
\[
 A(r_x-r_y)+jd_x\equiv0\pmod p .
\]
Indeed $p\nmid d_x$ and $d_x(m_x+j)=n+Ar_x+jd_x$.
The expression on the left has absolute value less than $Y$. It vanishes only at
$x=y$, $j=0$, by reduction modulo $A$ and the permutation property.
Thus these primes supply $\sigma qM/2$ in the diagonal entry, and at most
$qM2^{-K}$ in absolute value per row from later terms.

In absolute value, primes dividing $D$ contribute at most $q\log_2 D$ per row.
For $p\nmid W$ the step $W/d_x$ is invertible modulo $p$, so the
probability that $p\mid m_x+j$ is at most $1/p+1/W$.
The $1/W$ errors for $p\le W$ sum to at most one. For
$z=1+1/\log W$, the Euler product and integral comparison give
\[
 \sum_{p\le W}\frac1p\le e\sum_p p^{-z}
    \le e\log\zeta(z)\le e\log(1+\log W).
\]
Since $K<m_x\le3W^2$, at most $\log(3W^2+j)/\log W$ prime divisors exceed
$W$. This last bound has bounded average with weights $2^{-j-1}$.
Using $|\varepsilon_p|=1$ and summing over the rows gives
\[
 \E\left\|v(n)-\tfrac12\sigma qM\,\mathbf e_y\right\|_1
 \ll qN\big(M2^{-K}+\log D+1+\log\log W\big)=o(qM),
\]
where $\mathbf e_y$ is the $y$th unit vector.
Choose one column for each $y$ with error below $qM/4$.
The resulting matrix is strictly diagonally dominant by columns and
each column has $\ell^1$ norm less than $qM$. Thus $V$ is nonsingular
(apply the largest-coordinate argument to $V^{\mathsf T}v=0$).
Hadamard's inequality \cite{H} gives
\[
 0<|\det V|\le(qM)^N=2^{o(KN)},
\]
contradicting \eqref{det}.
\end{proof}

\noindent\textbf{Lean verification.} The supplement proves the signed theorem and the series identity in Lean 4. It uses a block determinant identity, a divisor count in place of the zeta estimate, and explicit parameters.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}